\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=1in,top=.95in,bottom=.81in,headheight=16pt,headsep=17pt,footskip=29pt]{geometry}
\makeatletter
\def\ps@lemma{%
  \def\@oddhead{\vbox{\hbox to\textwidth{\normalfont\small
    \textit{Project Lemma}\enspace\PLnumber\hfil
    \@date\enspace$\cdot$\enspace Version~\PLversion}%
    \vskip4pt\hrule height .35pt}}%
  \def\@oddfoot{\normalfont\small\hfil\thepage\hfil}%
  \let\@evenhead\@oddhead\let\@evenfoot\@oddfoot}
\renewcommand{\maketitle}{%
  \par\begingroup\centering
  {\LARGE\bfseries\@title\par}\vskip10pt
  {\large\@author\par}\endgroup\vskip5pt}
\makeatother
\newcommand{\PLsubjects}[2]{\par\begingroup\small
  \noindent\textbf{Keywords}\quad #1\par
  \noindent\textbf{Mathematics Subject Classification (2020)}\quad #2\par\endgroup}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{plain}
\newcommand{\PLreferences}{%
  \small\let\PLorigbib\thebibliography
  \renewcommand{\thebibliography}[1]{\PLorigbib{##1}%
    \setlength{\itemsep}{1pt}\setlength{\parsep}{0pt}}}
\newcommand{\PLnumber}{026}
\newcommand{\PLversion}{1.0.4}
\ifdefined\XeTeXversion
\newcommand{\PLpaint}[2]{#2}
\newcommand{\PLbox}[2]{\begingroup\setbox0=\hbox{\kern\fboxsep #2\kern\fboxsep}%
\rlap{\PLpaint{#1}{\vrule width\wd0 height\ht0 depth\dp0}}\box0\endgroup}

\else
\IfFileExists{lmodern.sty}{\usepackage[T1]{fontenc}\usepackage{lmodern}}{}
\usepackage{xcolor}
\let\PLbox\colorbox
\let\PLpaint\textcolor
\definecolor{sea}{HTML}{185B61}
\definecolor{hot}{HTML}{AA3926}
\definecolor{ice}{HTML}{F1F4F5}
\definecolor{sky}{HTML}{D4E5F5}
\definecolor{mint}{HTML}{CDE8DE}
\definecolor{cream}{HTML}{F9E8B8}
\definecolor{rose}{HTML}{FADCD3}
\definecolor{lilac}{HTML}{E3DFF7}
\fi
\ifdefined\XeTeXversion
\DeclareFontFamily{TU}{plcode}{}\DeclareFontShape{TU}{plcode}{m}{n}{<-> "[lmmono10-regular]"}{}
\fi
\hypersetup{pdftitle={A Counterexample to the Interval Chomp Conjecture},pdfauthor={Troy Valiyaparampil},pdfsubject={Chomp on interval-generated numerical semigroups. An infinite family of counterexamples at offset six to Conjecture 8.1 of Garc\'ia-Marco and Knauer.},
  pdfkeywords={Chomp, numerical semigroups, poset games, finite automata, MSC 91A46, 20M14, 68Q45}}
\newcommand{\N}{\mathbb N}
\newcommand{\tile}[3]{\begingroup\setlength{\fboxsep}{2.1pt}\PLbox{#1}{\makebox[2.45em]{\strut\PLpaint{#2}{#3}}}\endgroup}
\newcommand{\gone}[1]{\tile{ice}{gray}{#1}}
\newcommand{\live}[1]{\tile{mint}{sea}{#1}}
\newcommand{\late}[1]{\tile{sea}{white}{\textbf{#1}}}
\newcommand{\hit}[1]{\tile{hot}{white}{\textbf{#1}}}
\ifdefined\XeTeXversion\else\definecolor{gray}{HTML}{50575C}\fi
\newcommand{\captionline}[2]{\par\smallskip{\small\noindent\textbf{Figure #1.} #2\par}\medskip}
\newcommand{\paperurl}{https://github.com/troytsv/project-lemma/tree/interval-chomp-counterexample-v1.0.4/problems/026-interval-chomp-counterexample}
\newcommand{\fileurl}{https://github.com/troytsv/project-lemma/blob/interval-chomp-counterexample-v1.0.4/problems/026-interval-chomp-counterexample}
\title{A Counterexample to the Interval Chomp Conjecture}
\author{Troy Valiyaparampil\\{\small Independent researcher}}
\date{19 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Garc\'{i}a-Marco and Knauer conjectured that for each fixed positive integer \(c\) and all sufficiently large \(a\), the first player wins Chomp on the numerical semigroup generated by the interval from \(a\) to \(2a-c\) exactly when both \(a\) and \(c\) are odd. We disprove the conjecture. For \(c=6\) and every odd \(a\ge39\), the first player wins by choosing \(11a-8\). Encoding the surviving columns by four letters reduces the verification to a finite calculation on sets of automaton states. A pair of transition tables can be repeated arbitrarily often, giving a single certificate for the whole family.
\end{abstract}
\PLsubjects{Chomp, numerical semigroups, poset games, finite automata}{91A46, 20M14, 68Q45}

\section{An even offset}

Write \(S(a,c)=\langle a,a+1,\ldots,2a-c\rangle\) for the additive submonoid of \(\N=\{0,1,\ldots\}\) generated by this interval, where \(1\le c<a\). In Chomp on \(S=S(a,c)\), a move at a surviving \(x\) removes all surviving elements of \(x+S\). The players alternate. Whoever takes zero loses.

Garc\'{i}a-Marco and Knauer \cite[Conjecture~8.1]{gmk} ask whether, for each \(c\), there is a threshold \(a_c\) such that for all \(a\ge a_c\) the first player wins if and only if \(a\) and \(c\) are odd. Their Proposition~4.2 determines when the least positive element \(a\) wins as an opening. The issue is whether some other opening can succeed when \(a\) fails.

\begin{theorem}\label{main}
For every odd \(a\ge39\), the move \(11a-8\) wins Chomp on \(S(a,6)\).
\end{theorem}

\noindent For any proposed threshold \(N\) at \(c=6\), take \(a=2N+39\). The theorem contradicts the necessity of odd \(c\).

Two earlier examples \cite[Table~1]{five} illustrate the difficulty. At offset six the openings 97 and 163 win for \(a=11\) and \(13\), respectively. Any finite list of examples allows a larger threshold. We give a computer-assisted proof that covers all the indicated \(a\) at once. The argument has two parts. First, record a position by a word of length \(a\) over four letters. Increasing \(a\) by two adds a pair of columns to the opening position. Second, check that a proposed rule for recognizing losing words is correct even when play has changed the letters in those columns. The rule has a fixed number of states, so the check can cover every number of inserted pairs.

The theorem gives a sufficient bound. We do not determine the least such bound or classify the remaining offsets.

\newpage
\section{The five gaps}

Fix \(c=6\) and \(a\ge39\). Two generators sum to every integer in \([2a,4a-12]\), a range containing a complete interval of length \(a\). Adding copies of \(a\) gives
\[
 S=\{0\}\cup[a,2a-6]\cup[2a,\infty)
\]
with integer intervals throughout. After a positive opening \(x\) every integer at least \(x+2a\) has disappeared. We can omit zero and let the player with no move lose.

Write \(qa+i\) in row \(q\ge1\), column \(0\le i<a\). The last five places of row one are gaps. Within each column the playable places that survive form an initial segment, since the difference between consecutive rows is \(a\in S\). Write \(H_i\) for the first \emph{playable} row missing from that column. Thus \(H_i\ge2\) in the last five columns, even on an empty board. Figure~1 shows the cut made by the opening at 421.

\begin{center}
\begingroup\small\setlength{\tabcolsep}{1.2pt}\renewcommand{\arraystretch}{1.08}
\begin{tabular}{r*{11}{c}}
&\multicolumn{11}{c}{Column \(j\)}\\
Row & 24 & 25 & 26 & 27 & 28 & 29 & 30 & 31 & 32 & 33 & 34\\[2pt]
13 & \gone{531} & \gone{532} & \gone{533} & \gone{534} & \gone{535} & \gone{536} & \gone{537} & \gone{538} & \gone{539} & \gone{540} & \gone{541}\\[2pt]
12 & \gone{492} & \gone{493} & \late{494} & \late{495} & \late{496} & \late{497} & \late{498} & \gone{499} & \gone{500} & \gone{501} & \gone{502}\\[2pt]
11 & \live{453} & \live{454} & \live{455} & \live{456} & \live{457} & \live{458} & \live{459} & \gone{460} & \gone{461} & \gone{462} & \gone{463}\\[2pt]
10 & \live{414} & \live{415} & \live{416} & \live{417} & \live{418} & \live{419} & \live{420} & \hit{421} & \live{422} & \live{423} & \live{424}\\[2pt]
9 & \live{375} & \live{376} & \live{377} & \live{378} & \live{379} & \live{380} & \live{381} & \live{382} & \live{383} & \live{384} & \live{385}\\[2pt]
\end{tabular}\endgroup

\end{center}
\captionline{1}{Part of the board for \(a=39\) after the move \textbf{421}. Grey cells have disappeared. Among the displayed cells in row 12, precisely 494--498 survive. Their differences from 421 are the five gaps 73--77. The cell at 493 disappears because \(493-421=72\) is a generator.}

For a move at \(qa+i\), the new height in column \(j\) is
\begin{equation}\label{cap}
 H'_j=\min\{H_j,q+C_i(j)\},\qquad
 C_i(j)=\begin{cases}
 0&j=i,\\
 2+[i-j\le5]&j<i,\\
 1+[j-i\ge a-5]&j>i .
 \end{cases}
\end{equation}
Brackets give 1 for a true statement and 0 otherwise. To the left, the difference \(a+j-i\) is too small. The next candidate \(2a+j-i\) falls in a gap precisely when \(i-j\le5\), in which case the next row works. To the right the first candidate is \(a+j-i\), and the same five gaps give the last line. Every higher row is then removed.

After 421 and 84, the reply 157 survives because \(157-84=73\). The certificate below identifies it as a winning reply. In column coordinates the two moves are five columns apart, at \(i=6\) and \(j=1\). Shortening the exception in~\eqref{cap} by one would delete this answer.

\newpage
\section{Positions as words}

After the opening let \(k=\min_i H_i\) and put \(h_i=H_i-k\). The opening \(11a-8=10a+(a-8)\) gives \(k=10\). Heights can only decrease. A missing playable place excludes its entire translate of \(S\), since the already removed set is closed under addition of \(S\). Applying~\eqref{cap} to a missing place in row \(k\) gives \(H_j\le k+3\) in every column. Thus
\[
             1\le k\le10,\qquad h=h_0\cdots h_{a-1}\in\{0,1,2,3\}^{a}.
\]
Keep \(k\) as part of the description. At \(k=1\), for instance, the empty board has word \(0^{a-5}1^5\), where exponents denote repetition.

\paragraph{A domain closed under play.}
For each \(k\) let \(D_k\) consist of the words satisfying the following conditions.
\begin{enumerate}
\item The minimum letter is zero. If \(k=10\), some zero occurs at or before column \(a-8\). If \(k=1\), the last five letters are positive.
\item For every \(i<j\),
\begin{equation}\label{ineq}
\begin{aligned}
 h_j&\le h_i+1 &&\text{if } j-i\le a-6,\\
 h_i&\le h_j+2 &&\text{if } j-i\ge6 .
\end{aligned}
\end{equation}
\end{enumerate}
At \(k=10\), column \(a-8\) still has height 10 because the opening remains absent. We allow the zero to occur earlier instead. The inequalities express closure of the missing places under addition of a generator. From column \(i\) to a larger \(j\) the generator must be \(a+j-i\). In the other direction it must be \(2a+i-j\). Within a column closure is automatic. Iteration gives closure under any sum of generators.

Conversely each such word describes a finite board by retaining the playable rows below \(H_i=k+h_i\) in column \(i\). A move adds another translate of \(S\) to the missing set, preserving closure. Its row \(q\) and column \(i\) satisfy exactly
\begin{equation}\label{legal}
 1\le q\le k+2,\qquad q<H_i,\qquad q>1\ \text{or}\ i\le a-6 .
\end{equation}
The new minimum is \(r=\min(k,q)\) by~\eqref{cap}. If \(r=10\), a former zero at or before \(a-8\) remains a zero. The height bound again follows from a missing place of minimum height. Hence the new word \(h'_j=H'_j-r\) lies in \(D_r\).

We need only this inclusion. For example, the heights \(10,11,\ldots,11\) satisfy the conditions but still allow the opening \(11a-8\), so they cannot occur after it.

\paragraph{The reply in Section~2.}
After 421 and 84 the minimum is 2, in column 6. The first six columns have heights \(4,5,5,5,5,5\). Taking 157 cuts the second of these to 4 and changes no other height. The resulting word is \(2^2\,3^4\,0\,1^{32}\) at \(k=2\), with 82 positive elements remaining.

\newpage
\section{A certificate for losing positions}

For each \(k\), a finite automaton assigns a bit \(P_k(h)\) to the word. We will verify
\begin{equation}\label{equation}
 P_k(h)=1\quad\Longleftrightarrow\quad
 \text{every legal move gives }P_r(h')=0
 \qquad (h\in D_k).
\end{equation}
On the empty board the right side holds. Each move strictly decreases the number of surviving positive elements, so induction identifies the words labelled 1 with precisely the losing positions. In particular, after any move from such a word the other player can return to one by a legal reply.

\paragraph{Reading a word.}
The certificate gives 41 tables per \(k\), with four entries per state. An entry gives the next state for the letter read. Table, state and letter indices start at zero. Start in state 1 and accept if the final state is 1. For \(a=39+2n\), the sequence of table indices is
\begin{equation}\label{stages}
      0,\ldots,14,\quad (15,16)^n,\quad 17,\ldots,40 .
\end{equation}
The fixed prefix of 15 columns and suffix of 24 give the shortest length \(15+24=39\). Each traversal of the pair \((15,16)\) adds two columns, so the certificate covers exactly the lengths \(39+2n\) for \(n\ge0\). Stages 15 and 17 share an input state space, so the same state can enter another pair or pass to the suffix. At a suffix stage \(j\ge17\), the physical column is \(j+a-41\). In particular, stages 33 and 36 correspond to columns \(a-8\) and \(a-5\).

\paragraph{Reading the opening.}
The opening cuts its own column at row 10, the seven following columns at row 11 and the preceding five at row 13. All earlier columns end just below row 12. Its word is \(2^{a-13}3^5\,0\,1^7\). At \(k=10\) the tables give the following computation.
\begin{center}
\begingroup
\setlength{\unitlength}{1pt}
\newcommand{\st}[1]{\PLbox{sea}{\makebox[24pt]{\strut\PLpaint{white}{\textbf{#1}}}}}
\small
\begin{picture}(390,104)
\put(25,19){\makebox(0,0){\st{1}}}
\put(163,19){\makebox(0,0){\st{171}}}
\put(163,84){\makebox(0,0){\st{176}}}
\put(365,19){\makebox(0,0){\st{1}}}
\put(43,19){\makebox(102,0){\rule[2pt]{91pt}{0.5pt}\kern-2pt\(\rightarrow\)}}
\put(181,19){\makebox(166,0){\rule[2pt]{155pt}{0.5pt}\kern-2pt\(\rightarrow\)}}
\put(94,32){\makebox(0,0){\(2^{15}\)}}
\put(264,32){\makebox(0,0){\(2^{11}\,3^5\,0\,1^7\)}}
\put(94,6){\makebox(0,0){\small tables 0--14}}
\put(264,6){\makebox(0,0){\small tables 17--40}}
\put(155,31){\makebox(0,0)[b]{\rule{0.5pt}{35pt}}}\put(155,67){\makebox(0,0){\(\uparrow\)}}
\put(171,72){\makebox(0,0)[t]{\rule{0.5pt}{35pt}}}\put(171,36){\makebox(0,0){\(\downarrow\)}}
\put(146,53){\makebox(0,0)[r]{\PLpaint{hot}{\(2\)}\ \ (table 15)}}
\put(180,53){\makebox(0,0)[l]{\PLpaint{hot}{\(2\)}\ \ (table 16)}}
\end{picture}
\endgroup

\end{center}
\captionline{2}{The opening for \(a=39\) takes the straight path. Each additional pair of columns makes one circuit through state 176. The suffix and the state at which it starts are unchanged.}

It follows that the opening leaves a word labelled 1. This calculation alone says nothing about the winner. On later turns the letters in the middle need no longer be twos. The rest of the proof checks~\eqref{equation} with those letters free to vary, subject only to the domain conditions.

\paragraph{Finding the tables.}
For two fixed widths, 43 and 45, we encoded losing positions by decision diagrams, with one variable for each gap of \(S\) measured from the least missing positive element of \(S\). Reordering by columns and identifying prefixes admitting the same accepted suffixes gave layered automata. Comparing the two widths after renumbering states suggested the repeated pair in~\eqref{stages}. We now treat the resulting tables as data. The full input is 28,523 rows of four integers, stored in ten arrays in \href{\paperurl/checks}{\texttt{checks/certificate.gz}}.
\newpage
\section{Testing all moves in one pass}

Read a word backwards. At a cut just before a suffix, store the set \(Y\) of states from which that suffix would be accepted. For the empty suffix this set is \(\{1\}\). When prepending a letter we take its inverse image under the corresponding transition. We need such sets for the parent word and also for its possible children.

Fix a minimum \(k\). Suppose column \(i\), of height \(H=k+h_i\), is being prepended at stage \(j\). For minimum \(s\) let \(T_{s,j}(u,b)\) be the next state from \(u\) on letter \(b\). Write
\[
  I_s(b,Z)=\{u:T_{s,j}(u,b)\in Z\}.
\]
The parent update is \(Y'=I_k(h_i,Y)\). For each possible move row \(q=1,\ldots,k+2\), put \(r=\min(k,q)\) and abbreviate
\[
             F_t(Z)=I_r(\min(H,q+t)-r,Z).
\]
The argument of \(I_r\) is always a letter for \(1\le t\le3\). If \(q<k\) the cap is at most \(r+3\), and otherwise \(H\le r+3\). In both cases \(H\) and the cap are at least \(r\).

The following twelve sets per row suffice. On the right of each update all sets refer to the old suffix.

\paragraph{Moves still to the left.}
Let \(R_e\), \(0\le e\le5\), test acceptance by the child automaton on the suffix when heights are capped at \(q+1\), with cap \(q+2\) in the final \(e\) columns of the whole word. Initially each is \(\{1\}\). Thus
\[
                   R'_e=F_{1+[i\ge a-e]}(R_e).
\]
For a move in column \(i\), precisely the last \(w=\max(0,5-i)\) columns to its right have the higher cap, by~\eqref{cap}.

\paragraph{Moves inside the suffix.}
Let \(B_d\), \(0\le d\le5\), consist of states from which \emph{some} legal move in row \(q\) inside the suffix yields acceptance there. Its distance from the start of the suffix is \(d\), with distances at least five grouped into class 5. Initially all \(B_d\) are empty. The updates are
\begin{align*}
 B'_0&=\begin{cases}I_r(q-r,R_w)&\text{if \((q,i)\) is legal},\\
                     \varnothing&\text{otherwise},\end{cases}\\
 B'_d&=F_3(B_{d-1}) \qquad(1\le d\le4),\\
 B'_5&=F_3(B_4)\cup F_2(B_5).
\end{align*}
The first line places the move at the newly read column. For a move farther right the distance increases by one. A former distance four becomes five, so the new column still has cap \(q+3\). A former distance at least five becomes at least six, with cap \(q+2\). This accounts for both terms in the last line and proves the updates by induction.

For the reply \(157=4\cdot39+1\) after 421 and 84, we have \(k=2\), \(q=4\), \(i=1\) and \(H_1=5\). Thus \(w=4\) and the first line gives \(B'_0=I_2(2,R_4)\). The letter 2 is the new height 4 minus the minimum 2, as in Section~3.

\newpage
\section{Closing the repeated pair}

\paragraph{Admissibility.}
Table~\ref{layout} lists the sets of Section~5 and the data needed to test membership in \(D_k\). All entries describe the same suffix.

\begingroup
\small
\renewcommand{\thetable}{1(\alph{table})}
\refstepcounter{table}\label{layout}
\medskip\noindent\textbf{Table~\thetable.} One suffix record for fixed \(k\). For each \(q=1,\ldots,k+2\) we store six \(R_e\) and six \(B_d\).\par
\smallskip
\noindent\renewcommand{\arraystretch}{1.12}\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\hline
Field & Information retained & Empty suffix\\
\hline
\(Y\) & States accepting the parent suffix & \(\{1\}\)\\
\(R_e\) & States accepting the suffix capped at \(q+1\), or \(q+2\) on the last \(e\) columns & \(\{1\}\) each\\
\(B_d\) & States accepting after a legal move in row \(q\), distance class \(d\) & \(\varnothing\) each\\
Six maxima & Largest suffix letter outside the last \(e\) columns & 0 each\\
Zero distance & Distance to the rightmost zero, capped at five & Absent\\
Zero flag & A zero occurs in the required range & False\\
\hline
\end{tabular*}\par
\endgroup
\medskip
\noindent For \(0\le e\le5\) store the maximum suffix letter outside the final \(e\) columns of the whole word, using 0 for an empty maximum. On prepending \(h_i\), the first inequality of~\eqref{ineq} requires the maximum with \(e=\max(0,5-i)\) to be at most \(h_i+1\). Update each maximum by including \(h_i\) if \(i<a-e\).

The second inequality can fail only for a 3 followed at distance at least six by a zero. Store the distance from the start of the old suffix to its rightmost zero, truncated at five, with a separate value for absence. If the old suffix contains a zero, increment the distance up to five, even when prepending another zero. If it contains none, prepending zero sets the distance to zero, while a positive letter leaves it undefined. A prepended 3 is forbidden if the \emph{old} distance is five. Enforce the last-five restriction at \(k=1\), and keep a flag for a zero in the required range. Test the flag only after the whole word has been read.

\paragraph{Saturation.}
Write \(L_j(U)\) for all records obtained from a set \(U\) by prepending one allowed letter at stage \(j\). Equal records have identical extensions. All position tests use either the first five columns or fixed distances from the right end. Every inserted column lies between columns \(15\) and \(a-25\), inclusive. Throughout this range \(w=0\), the last-five restriction is inactive, and a zero counts even for \(k=10\). Thus the boundary tests at stage \(j\) give the same answers on every visit. To compute \(w\) and test \(i\ge a-e\), \(i\le a-6\) and \(i\le a-8\), we may replace \((i,a)\) by \((j,41)\). Write \(F=L_{15}\circ L_{16}\) and begin at the empty suffix.
\[
\begin{aligned}
 &\text{Apply stages }40,39,\ldots,17\text{ to obtain }U_0.\\
 &U\gets U_0,\quad V\gets U_0.\\
 &\text{While }V\ne\varnothing:\quad W\gets F(V)\setminus U,\quad U\gets U\cup W,\quad V\gets W.\\
 &\text{Apply stages }14,13,\ldots,0\text{ to }U\text{ and test the zero flag.}
\end{aligned}
\]
Each record has finite range and \(F\) distributes over unions. At termination \(U\) contains \(U_0\) and is closed under \(F\), while every added record belongs to some iterate. Hence \(U=\bigcup_{n\ge0}F^n(U_0)\). Recording the parent and all children together preserves the common length and the same choice of letters.

For every remaining record the calculation checks
\begin{equation}\label{final}
    1\in Y \quad\Longleftrightarrow\quad
    1\notin B_d \text{ for every row \(q\) and every \(d\)} .
\end{equation}
By Section~5 the right side rules out exactly the moves to accepted children. Thus~\eqref{final} proves~\eqref{equation} at all lengths in~\eqref{stages}.

\newpage
\section{The finite calculation}

Table~\ref{counts} gives the saturation counts for the records in Table~\ref{layout}. The last two columns distinguish records admitting a move to an accepted child from those in which the parent is accepted. Each admissible final record falls in exactly one column. At \(k=10\) even the fourth application of the pair adds three records. Stopping at a prescribed short length would require a separate justification.

\begingroup
\small
\renewcommand{\thetable}{1(\alph{table})}
\refstepcounter{table}\label{counts}
\medskip\noindent\textbf{Table~\thetable.} Distinct suffix records. The final zero in each row records closure.\par
\smallskip
\centering
{\setlength{\tabcolsep}{7pt}\renewcommand{\arraystretch}{1.12}
\begin{tabular}{r r l r r}
\hline
\(k\)&\(|U_0|\)&New records per pair&Child&Parent\\
\hline
1&923&0&474&43\\
2&21\,913&6, 0&1\,092&72\\
3&31\,927&235, 0&658&21\\
4&24\,394&27, 1, 0&917&74\\
5&35\,793&0&751&25\\
6&26\,684&218, 62, 0&644&6\\
7&2\,805&21, 10, 0&401&12\\
8&9\,182&3, 0&1\,373&61\\
9&63\,596&0&1\,440&72\\
10&35\,559&501, 305, 142, 3, 0&685&5\\
\hline
\end{tabular}}\par
\endgroup

\paragraph{Reproduction.}
In the \href{\paperurl/checks}{\texttt{checks}} directory run \texttt{python -B reverse.py} with Python~3.10 or later and assertions enabled. Line \(k\) of the decompressed certificate is a JSON array indexed by stage, then by state and then by letter. State sets are stored as integers, with bit \(u\) representing state \(u\). For example the initial mask for \(\{1\}\) is 2. The routine \texttt{prepend} carries out one \(L_j\). The program tests~\eqref{final} on each admissible final record before comparing the counts with Table~\ref{counts}.

\begin{proof}[Proof of Theorem~\ref{main}]
Every admissible final record satisfies~\eqref{final}. The saturation argument and the inverse-image updates prove~\eqref{equation} on the domain of Section~3. The opening leaves an accepted word by Figure~2, hence a losing position for the second player.
\end{proof}

\paragraph{Playing the strategy.}
After the opponent moves, try the remaining positive elements in increasing order, stopping when the resulting word is accepted. Equation~\eqref{equation} guarantees such a reply whenever the opponent has made a positive move from an accepted board. For \(a=39\), \href{\fileurl/checks/replies39.txt}{\texttt{checks/replies39.txt}} lists one answer to each of the 420 possible positive replies to 421.

For instance, after 421 and 389 there are 382 legal choices. Exactly fourteen return to an accepted position, namely \(356,358,\ldots,380\) and \(383\). They all use the same entry at the last column, in table 40 for \(k=9\), state 1, letter 0. Changing this entry from 1 to 0 leaves Figure~2 intact but removes every accepted answer to 389.

\section*{Concluding remarks}

Figure~2 follows a single state around a loop. To prove that the opening wins, Section~6 closes a set of suffix records under the same pair of stages, allowing every admissible choice of letters and tracking all replies together. The fixed ends of~\eqref{stages} leave \(a=37\) outside this test. The certificate is specific to \(c=6\) and gives no conclusion for \(c=8\) or \(10\).

\newpage

\section*{Related work}

Garc\'{i}a-Marco and Knauer \cite[\S6]{gmk} encode a position by its first missing element and a subset of the gaps. Their recurrence bounds the search for a winning opening for a \emph{fixed} semigroup. Here the number of gaps grows with \(a\). Subtracting the minimum height gives a fixed alphabet, and~\eqref{stages} lets a single calculation handle words of unbounded length.

The deleted set is a semigroup ideal. Its least representatives modulo \(a\) are \(aH_i+i\). Taking the union with \(x+S\) takes coordinatewise minima. This is the ideal-coordinate operation of Casabella, D'Anna and Garc\'{i}a-S\'anchez \cite[\S4]{ideals}, with the original residues retained here. Liang \cite[\S3.4]{liang} studies the construction and verification of candidate automata for combinatorial games. Our verification uses a single bit on the entire admissible domain, so a position cannot be left unclassified.

Galv\'an Mart\'in \cite[p.~43]{galvan} mentions work on generalized arithmetic sequences omitted from her thesis. Its scope is unknown.

\section*{Verification}

A separate Lean~4 proof verifies the same result by subtracting languages. For a fixed minimum \(k\), begin with a language containing \(D_k\). For each \(q=1,\ldots,k+2\), remove the words admitting an accepted child by a move in row \(q\). The final language agrees with the proposed accepting language on \(D_k\). The 75 row checks use local identities for both successors at the repeated pair. Induction on the unread suffix proves their soundness.

In \href{\fileurl/formal/SpecSix.lean}{\texttt{formal/SpecSix.lean}} the board retains zero and a winning strategy is a tree covering every nonzero reply. The theorem \texttt{JournalSix.verified} proves both the winning opening and the negation of the conjecture. The \href{\fileurl/formal/VERIFICATION.md}{verification instructions} use Lean~4.36.0 with its core library. The certificate, checkers and proof sources are available at
\par\smallskip\noindent{\ttfamily\footnotesize
\def\releaseurl{https://github.com/troytsv/project-lemma/releases/tag/interval-chomp-counterexample-v1.0.4}%
\href{\releaseurl}{\releaseurl}\par}

\paragraph{Contributions.} Troy Valiyaparampil directed the investigation and set the verification requirements. AI systems in OpenAI Codex found the counterexample, developed the proof, wrote the programs and Lean formalization, and drafted the paper. Google Gemini examined the argument and reported a successful Lean rebuild.

\PLreferences
\bibliographystyle{plain}
\bibliography{references}
\end{document}